\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Arithmetic Weight Spectra of Compatibility Obstructions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Arithmetic Weight Spectra of Compatibility Obstructions},
  pdfkeywords={Lie algebras, projection closure, Galois descent, scalar extension, generalized weights}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newcommand{\F}{\mathbb F}
\newcommand{\Fac}{\mathcal F}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\red}{\mathrm{red}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Arithmetic Weight Spectra\\of Compatibility Obstructions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Fix a finite Galois extension $M/K$. Which integer sequences on
its intermediate fields occur as the weights of one algebra
pair defined over $K$? The first weight determines which arities
of local projection tests realize the pair. Higher weights count
the operator block tests needed to force a given defect dimension.
We prove that the finite rows must have the same length, be
nondecreasing, be invariant under conjugation and satisfy two
inequalities along field towers. These conditions suffice.
A single solvable Lie pair realizes any such table, in dimension
linear in the largest entry for fixed Galois group and row length.
We also compute the greatest realizable table below given integer
bounds. A field extension is separable exactly when it preserves
the number of finite weights for every pair. Over each nonseparable
extension a metabelian Lie pair can realize any prescribed increase
of the first weight, including a jump to infinity.
\end{abstract}

\noindent\textbf{Keywords:} Lie algebra, projection closure, scalar extension, Galois descent, generalized weight.

\noindent\textbf{2020 Mathematics Subject Classification:} 17B30, 16S50, 12F10, 94B05.

\section{One pair over many fields}\label{sec:intro}

Let $M/K$ be biquadratic and fix one of its three quadratic
subfields $E$. For a fixed $k\ge2$, can projection tests on at
most $k$ coordinates realize the same algebra pair over $E$ and
$M$ but fail over $K$ and the other two quadratic subfields?
The answer is yes, even for a metabelian Lie algebra defined
over $K$. Thus the degree of a field alone does not decide the
question. We determine all possible answers simultaneously for
every intermediate field of any finite Galois extension.

\subsection{The first weight and its higher analogues}
All algebras are finite dimensional over a field $K$. We consider
ordinary Lie algebras, with alternating bracket even in characteristic
two, and associative algebras in the category without a specified
unit. Ideals in the latter case are two-sided. A \emph{pair}
$(Q,L)$ consists of a nonzero algebra and a proper subalgebra
containing no nonzero ideal of $Q$. We call this last condition
\emph{core-freeness}. A supplement of $L$ is an ideal $N$ such
that $L+N=Q$. Subscripts on a pair denote extension of scalars.

For a subalgebra $R\le\prod_{i\in I}B_i$ with $I$ finite let
\[
 R^{[k]}=\{x\in\textstyle\prod_i B_i:
          \pi_E(x)\in\pi_E(R)\text{ for every }E\subseteq I,\ |E|\le k\}.
\]
A \emph{realization at arity $k$}, where $2\le k<|I|$, consists
of a subdirect $R$ (each one-coordinate projection is onto) and
a surjective homomorphism $q:R^{[k]}\to Q$ with $R=q^{-1}(L)$.
Then $\ker q$ is the largest ideal of $R^{[k]}$ inside $R$, by
core-freeness. Only the pair is fixed. The factors, the number
of coordinates and the maps may vary with the field and with $k$.

Put $\alpha(x)=\ad x$ for Lie algebras and $\alpha(x)y=xy$ in the
associative case. Form the unital associative algebra
\begin{equation}\label{eq:A}
 A=K\langle 1,\alpha(Q)\rangle\subseteq\End_K(Q),\quad
 J=\Jac(A),\quad A/J=\prod_{i\in\Theta} A_i
\end{equation}
with simple factors $A_i$. Write $\alpha_i:Q\to A_i$ for the
induced maps. For each $i$, let $E_i$ be the $(\dim_K A)$th
power of the inverse image in $A$ of the ideal $A_i$ of $A/J$.
A subset $C=\{i_1,\ldots,i_c\}$ is a \emph{face} if some ordering
has $E_{i_c}\cdots E_{i_1}\ne0$ in $A$. The empty product is $A$.
Deleting factors from a product of ideals can only enlarge it,
so the faces form a simplicial complex $\Delta_Q$.

For $U\subseteq\Theta$ put
\begin{equation}\label{eq:defect}
 Z_Q(U)=\bigcap_{i\in U}\ker\alpha_i,\qquad
 r_{Q,L}(U)=\dim_K Q/(L+Z_Q(U)).
\end{equation}
Here $Z_Q(\varnothing)=Q$ and the quotient is a vector space.
The ideal $Z_Q(U)$ is the largest ideal whose operators vanish
in all blocks of $U$. Its image in $Q/L$ misses exactly
$r_{Q,L}(U)$ dimensions. With $\min\varnothing=\infty$, define
\begin{equation}\label{eq:weight}
 w_j(Q,L)=\min\{a\ge1:r_{Q,L}(C_1\cup\cdots\cup C_a)\ge j,\
                       C_i\in\Delta_Q\},\qquad j\ge1.
\end{equation}
We call $\rho=w_1$ the \emph{capacity}. All singleton sets
are faces. Hence the finite part has length $r_{Q,L}(\Theta)$.
Only the first weight is used as an arity threshold.
For example, $w_1>k$ says that for every union of $k$ faces
there is still a supplement whose operators vanish in all
the selected blocks. Theorem~\ref{th:arity} turns precisely this
condition into a realization at arity $k\ge2$.

\subsection{The numerical inverse problem}
Let $M/K$ be finite Galois with group $\Gamma$. Write $M^H$ for
the fixed field of $H\le\Gamma$. Define
\begin{equation}\label{eq:delta}
 \delta(H,J)=\min_{g\in\Gamma}[H:H\cap gJg^{-1}].
\end{equation}
The direction matters. If $J\le H$ then
$\delta(H,J)=[H:J]$ and $\delta(J,H)=1$.

\begin{mainA}[Simultaneous realization]
Fix $r\ge1$ and positive integers $a_j(H)$ for $H\le\Gamma$,
$1\le j\le r$. There exists a pair $(Q,L)$ over $K$ satisfying
\[
 w_j(Q_{M^H},L_{M^H})=
 \begin{cases}a_j(H)&1\le j\le r,\\ \infty&j>r\end{cases}
 \qquad\text{for every }H\le\Gamma
\]
if and only if the array satisfies
\begin{align}
 a_1(H)&\le\cdots\le a_r(H),\label{eq:row}\\
 a_j(gHg^{-1})&=a_j(H)\qquad(g\in\Gamma),\label{eq:conj}\\
 a_j(H)&\le a_j(J)\le[H:J]a_j(H)\qquad(J\le H).\label{eq:tower}
\end{align}
Under \eqref{eq:conj}, the tower condition is equivalent to
$a_j(J)\le\delta(H,J)a_j(H)$ for arbitrary $H,J\le\Gamma$.
The conditions are necessary for pairs in both classes. Every
admissible table has a solvable Lie realization with a nilpotent
ideal of class at most $r$ and abelian quotient. This realization
works over every extension $F/K$ by taking the row at
$H_F=\Gal(M/(M\cap F))$ in a common overfield.
\end{mainA}

For associative pairs the first weight, if finite, is at most
two by Proposition~\ref{prop:assoc}.
The case of an empty finite part is realized by the one-dimensional
abelian Lie algebra with $L=0$. For any fixed pair the length is
constant over separable extensions. Theorem A classifies numerical
tables, without classifying pairs up to isomorphism. The last
assertion about arbitrary $F$ concerns the constructed pairs.
Proposition~\ref{prop:size} gives matching orders of growth for
the least possible dimension at fixed $\Gamma$ and $r$.

\begin{mainB}[Greatest realizable minorant]
For any positive integer bounds $a_j(H)$, the greatest
realizable array $b$ with $r$ finite entries per row and
$b_j(H)\le a_j(H)$ everywhere is
\begin{equation}\label{eq:env}
 b_j(J)=\min_{\substack{H\le\Gamma\\j\le\ell\le r}}
                 \delta(H,J)a_\ell(H).
\end{equation}
\end{mainB}

For example, for a quadratic Galois extension prescribe upper
bounds $(3,2)$ at $K$ and $(5,7)$ at $M$. The largest possible
rows are $(2,2)$ and $(4,4)$. The second bound at the base field
constrains both entries at the larger field.

\begin{mainC}[Capacity and scalar extension]
For a pair over an arbitrary field, the realizable arities are
exactly the integers $2\le k<\rho$. Every weight is nondecreasing
under field extension. If $F/K$ is finite separable, then
\[
 w_j(Q,L)\le w_j(Q_F,L_F)\le [F:K]\,w_j(Q,L)
\]
for every finite entry. For any such extension the upper bound
can be attained simultaneously at all finite entries.

An arbitrary extension $F/K$ is separable if and only if it
preserves the number of finite entries for every pair.
For each nonseparable $F/K$, each positive integer $a$ and
each $b\in\{a,a+1,\ldots\}\cup\{\infty\}$, there exists a
metabelian Lie pair over $K$ with $\rho_K=a$ and $\rho_F=b$.
Subscripts on $\rho$ indicate the ground field.
\end{mainC}

\subsection{Background and proof strategy}
The projection problem uses the ideal diagrams of \cite{Li}.
For finite group actions, \cite{LiGroup} gives a first threshold
using centralizers of chief factors. Here the operators come
from multiplication or the Lie bracket, and the weight sequence
records defect dimensions after scalar extension. We give the
required Boolean-cube construction in Section~\ref{sec:arity}.
The first issue is how to replace a possibly infinite lattice of supplement ideals by
finitely many tests intrinsic to the pair. Products of the
$E_i$ in \eqref{eq:A} retain the interaction of distinct
blocks through the radical. Their images in $A/J$ alone would
lose all such products.

Two notions from coding theory enter the proof. Counting single
coordinates gives generalized Hamming weights \cite{Wei} and their
relative form \cite{LMVC,Liu}. Counting sets from a covering instead
is the cost underlying combinatorial metrics \cite{PMF}. We use
a relative support dimension with this cost and let a Galois
subgroup enlarge each chosen set to its orbit union. The
interpretation by a solvable Lie pair, including the simultaneous
descent of all these costs, is proved in Section~\ref{sec:real}.

For necessity we compare ranks on saturated unions of faces in
Section~\ref{sec:scalar}. For sufficiency we encode the given
integers in disjoint blocks of a permutation representation.
Section~\ref{sec:env} converts a covering condition into a rank
test in two ways. Transversals give a construction by disjoint
repetition words. A pair of nested codes then gives a linear
dimension bound. Sections~\ref{sec:fields} and \ref{sec:limits}
treat field conditions and failures of the separable bound.

\section{From ideal products to finitely many faces}\label{sec:ops}

Write $d=\dim_K Q$ and $D=\dim_K A$. For ideals $N,U$ of $Q$
let $N*U$ denote $[N,U]$ or $NU$, respectively. Both are ideals,
by Jacobi in the Lie case. All ideal products and brackets denote
linear spans. For an ideal $N$ put
\[
 I(N)=A\alpha(N)A,\qquad E(N)=I(N)^D,\qquad
 \sigma(N)=\{i:\alpha_i(N)\ne0\}.
\]
The powers of any ideal of $A$ stabilize by exponent $D$. Indeed,
a proper ideal has dimension at most $D-1$ and each strict drop
costs one dimension. In particular $E(N)$ and every $E_i$ are
idempotent ideals.

\begin{lemma}\label{lem:stable}
The stable value of $U,N*U,N*(N*U),\ldots$ is $E(N)U$, and
\[
 E(N)=\sum_{i\in\sigma(N)}E_i.
\]
An ideal $N$ is nilpotent if and only if $\sigma(N)=\varnothing$.
In particular $Z_Q(\Theta)$ is the largest nilpotent ideal of $Q$.
\end{lemma}
\begin{proof}
All operators in $A$ preserve every ideal of $Q$. It follows that
$I(N)U=N*U$, and iteration gives the first assertion.
The image of $I(N)$ modulo $J$ is the sum of the simple factors
indexed by $\sigma(N)$, and taking powers does not change that
image. For idempotent ideals $X,Y$ of $A$, inclusion $X\subseteq
Y+J$ implies $X\subseteq Y$. Indeed, the image of $X$ in $A/Y$
is idempotent and contained in the nilpotent image of $J$, hence
zero. As a sum of idempotent ideals is idempotent, equality of
the indicated images proves the formula.

If $\sigma(N)$ is empty, sufficiently many iterations on $Q$
vanish, so they vanish on $N$. Conversely, the first product with
$Q$ lies in $N$, and nilpotence of $N$ makes the iteration zero.
Then $E(N)=0$ by faithfulness of the action of $A$ on $Q$.
Each $\alpha_i$ is an algebra homomorphism, using the commutator
bracket in its target for Lie algebras. Thus $Z_Q(\Theta)$ is
itself an ideal with empty signature.
\end{proof}

A block is \emph{active} if $\alpha_i(Q)\ne0$. Inactive blocks
can be dropped from any face without changing its rank contribution.
In particular
\begin{equation}\label{eq:infty}
 \rho=\infty\quad\Longleftrightarrow\quad L+Z_Q(\Theta)=Q.
\end{equation}
When finite, every weight is at most $|\Theta|\le d$.
To see the last bound take a composition series of the faithful
$A$-module $Q$. If a factor $A_i$ of $A/J$ occurred on none of
the simple quotients, $E_i$ would lower the entire filtration,
contradicting $E_i^2=E_i\ne0$. After finding the $E_i$ one can
compute the complex by the recurrence
\[
 P(\varnothing)=A,\qquad
 P(C)=\sum_{i\in C}E_iP(C\setminus\{i\}),\qquad
 C\in\Delta_Q\ \Longleftrightarrow\ P(C)\ne0.
\]

\begin{lemma}[Two uses of a face]\label{lem:word}
Consider nonempty lists of ideals of $Q$, allowing repetitions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If a face meets every $\sigma(N_i)$, some ordering of the
list gives a nonzero iterated product
$N_{i_s}*(\cdots*(N_{i_2}*N_{i_1}))$.
\item In any nonzero iterated product, let $U_1=N_{i_1}$ and
$U_h=N_{i_h}*U_{h-1}$. The signatures at all positions
$h\ge2$ where $U_h=U_{h-1}$ meet a single common face.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), assign to each ideal a block in its signature lying on
the given face. In a nonzero ordered product for the face, delete
unused factors. Repeat each remaining factor next to itself as
many times as necessary, using idempotence. This gives a nonzero
product in the corresponding ordered product of the $E(N_i)$.
Apply it to $Q$ and use $E(N_i)\subseteq I(N_i)$ and
$I(N_i)Q\subseteq N_i$. The resulting iterated product contains
a nonzero subspace.

For (ii), start at $Q$ and at the selected positions apply just
$E(N_{i_h})$, in order. At each such position the original input
is fixed by $E(N_{i_h})$ by Lemma~\ref{lem:stable}. Since the
original values descend, the new values contain the original
ones at the retained steps. Expand the nonzero product by that
lemma and keep one nonzero term. Deleting repeated factors
leaves a face meeting the required signatures. For no selected
positions take the empty face.
\end{proof}

Consequently, for a nonempty finite family of labels, some ordering with $d+1$
copies of every label gives a nonzero product exactly when one
face meets every signature. Indeed, the initial position and
the strict drops in a nonzero product account for at most $d$
positions. Each label must therefore occur at a fixed step.
No division by a factorial is involved.

\section{The arity threshold}\label{sec:arity}

Let $\Fac$ consist of the facets (maximal faces) of the complex
induced on the active blocks. With no active blocks let
$\Fac=\{\varnothing\}$.

\begin{theorem}\label{th:arity}
At any integer $k\ge2$, a realization exists if and only if
$k<\rho$. In that case one can take $R^{[k]}=R^{[2]}$ on
\begin{equation}\label{eq:size}
 m=\sum_{C\in\Fac}\bigl(k\dim_K Z_Q(C)+1\bigr)\le|\Fac|(kd+1)
\end{equation}
coordinates.
\end{theorem}
\begin{proof}
\emph{Necessity.} Let $P=R^{[k]}$ and
$D_S=q(\ker(\pi_S|_P))$ for $S\subseteq I$. These ideals satisfy
\begin{equation}\label{eq:diagram}
 D_\varnothing=Q,\quad D_I=0,\quad
 D_T\subseteq D_S\ (S\subseteq T),\quad D_S*D_T\subseteq D_{S\cup T}.
\end{equation}
The product inclusion follows by lifting the two inputs and
looking at each coordinate of the union. Every $k$-set $E$
satisfies $L+D_E=Q$ since $\pi_E(R)=\pi_E(P)$.

For a face $C$, the tests $E$ for which $\sigma(D_E)$ meets $C$
cannot cover $I$. Otherwise Lemma~\ref{lem:word}(i) gives a
nonzero product contained in $D_I$. If $\rho\le k$, take at most
$k$ faces whose union $U$ has positive defect rank. For each face
choose one coordinate missed by all its indicated tests. Extend
the set of chosen coordinates to a $k$-set $E_0$. Its signature
misses every chosen face, so $D_{E_0}\subseteq Z_Q(U)$. This
contradicts $L+D_{E_0}=Q$.

\emph{Choosing the ideals.} Suppose $k<\rho$. Give each $C\in\Fac$
a disjoint coordinate set $I_C$ of size $k\dim Z_Q(C)+1$ and
put $I=\bigcup_C I_C$. Each $Z_Q(C)$ supplements the proper $L$,
so $|I|>k$. For each $k$-set $E$ set
\[
 U(E)=\bigcup_{C:\,E\cap I_C\ne\varnothing} C,\qquad
 N_E=Z_Q(U(E)).
\]
The union uses at most $k$ faces, hence $N_E$ supplements $L$.

Every iterated product on a sequence of tests covering $I$
vanishes, even if some tests occur repeatedly. Otherwise use
the descending values of Lemma~\ref{lem:word}(ii).
For a fixed $C$, put $e_C=\dim Z_Q(C)$. At least $e_C+1$
positions meet $I_C$. After the first such position the value
lies inside $Z_Q(C)$ and remains nonzero. At most $e_C-1$
subsequent strict drops are possible. Thus a fixed step meets
$I_C$, for every $C$. By the lemma a single face meets all the
fixed-step signatures. Remove its inactive blocks and extend it
to $C_*\in\Fac$. The fixed step meeting $I_{C_*}$ has signature
disjoint from $C_*$ by construction, a contradiction.

For $S\ne\varnothing$ take $D_S$ to be the sum of all iterated
products on nonempty finite sequences of tests whose union contains
$S$. Put $D_\varnothing=Q$. The vanishing just proved gives
$D_I=0$, and $D_E\supseteq N_E$. To check \eqref{eq:diagram},
multiply two words. In the associative case concatenate them.
In the Lie case repeated use of
$[[x,y],z]=[x,[y,z]]-[y,[x,z]]$ expresses the product as a sum
of words of the required form on the combined entries, by induction
on the length of the first word. Products with $Q$ preserve each
ideal. This proves all the inclusions.

\emph{Realizing the diagram.} We include the Boolean-cube construction
of \cite{Li}. With pointwise operations take the functions
\[
 f:2^I\to Q,\qquad f(U)=\sum_{S\subseteq U}a_S,\qquad a_S\in D_S .
\]
Recover the coefficients uniquely in order of increasing set size.
The product of two functions has coefficient
$\sum_{S\cup T=V}a_S*b_T$ at $V$, where $*$ on elements denotes
the original binary operation. Hence these functions form an algebra.
Use restriction to $2^{I\setminus\{i\}}$ as coordinate $i$ and
its image as $B_i$. Each restriction retains precisely the
coefficients with $i\notin S$. All proper coefficients are visible,
and $a_I=0$, so the map into the product is injective. Its image
$P$ is pairwise determined, since agreement in every pair forces
the same value for each visible coefficient wherever it occurs.

Evaluation $q(f)=f(I)$ is onto by constant functions. Vanishing
in coordinates $S$ leaves only coefficients indexed by supersets
of $S$. Their sum ranges over $D_S$ by taking $a_S$ alone.
Thus $q(\ker(\pi_S|_P))=D_S$. Put $R=q^{-1}(L)$. Since
$L+D_E=Q$, any element of $P$ can be adjusted into $R$ without
changing its projection on $E$. This holds for every $k$-set
and hence for all smaller tests. In particular $R$ is subdirect
and $P\subseteq R^{[k]}\subseteq R^{[2]}\subseteq P^{[2]}=P$.
\end{proof}

\begin{example}\label{ex:affine}
For $n\ge1$ let the abelian Lie algebra $T=K^n$ act
coordinatewise on an abelian $V=K^n$ and take
$Q=T\ltimes V$, $L=\{t\in T:\sum_i t_i=0\}$. Bracketing with
the coordinate vectors of $V$ proves core-freeness.
The diagonal operators have the zero weight and the $n$ coordinate
weights. Operators from $V$ send $T$ to $V$ and kill $V$, giving a
square-zero ideal. The active blocks are the individual coordinates,
and products between different active blocks vanish. Thus each face
contains at most one active block. A union has positive rank
exactly when it contains all $n$ active blocks. We get $w_1=n$ and $w_2=\infty$.
With $L=0$ on the same algebra we get $w_j=j$ for $1\le j\le n$.
\end{example}

\subsection{The exact cost for the split affine example}
For Example~\ref{ex:affine} with $L$ the sum-zero hyperplane of $T$,
we can also determine the least number of coordinates.
Write $C(v,s,k)$ for the minimum number of $s$-subsets of a
$v$-set needed to contain every $k$-subset, as in the standard
covering design notation \cite{Gordon}. Set $C(v,s,k)=\infty$
when $s<k$.

\begin{proposition}\label{prop:affcost}
For $2\le k<n$ the least number of coordinates in this example is
\[
 \min\{m>k:C(m,m-k-1,k)\le n\}.
\]
In particular it equals $(k+1)^2$ for $n=k+1$, and $2k+1$ for
$n\ge\binom{2k+1}{k}$.
\end{proposition}
\begin{proof}
Write $Q_i=K t_i\ltimes K v_i$ for the $i$th affine summand,
where $[t_i,v_i]=v_i$ and $t_i,v_i$ here denote basis elements.
Use $D_E$ from \eqref{eq:diagram} on a coordinate set $I$ of
size $m$. For every test $E$ of size $k$ the ideal $D_E$ contains
every $v_i$. Indeed it projects onto $V$ along $T$ since $L\subseteq
T$, and bracketing with $t_i$ isolates $v_i$. Say $E$ acts at $i$
if some element of $D_E$ has nonzero $t_i$-component.
Every test acts somewhere, since $L+D_E=Q$.

Let $B_i$ be the union of all tests acting at $i$. If at most
$k$ coordinates lay outside $B_i$, take a test covering those
coordinates and start with $v_i$ in its ideal. Bracket successively
with an acting element from each test acting at $i$. The result
is a nonzero multiple of $v_i$ in $D_I=0$. Thus $|B_i|\le m-k-1$.
Each test lies in some $B_i$, so enlarging these sets to size
$m-k-1$ gives the desired covering.

Conversely take such a covering $B_1,\ldots,B_n$, repeating
blocks if needed, and put $I_i=I\setminus B_i$. For $S\subseteq I$
define $D_S$ by direct sum, using in component $i$
\[
 Q_i \ \text{if } S\cap I_i=\varnothing,\qquad
 K v_i \ \text{if } \varnothing\ne S\cap I_i\ne I_i,\qquad
 0 \ \text{if } I_i\subseteq S.
\]
These ideals obey \eqref{eq:diagram}. Two nonempty intersections
give zero bracket in the component, and an empty intersection
does not alter the other intersection on taking a union.
Every test contains fewer than $|I_i|=k+1$ points and misses
some $I_i$ entirely. Hence $D_E$ contains $V$ and some $t_i$,
so it supplements $L$. Apply the construction of
Theorem~\ref{th:arity}.

If $n=k+1$, the $I_i$ must be pairwise disjoint, as an overlap
would give a set of at most $k$ points meeting all of them.
Disjoint sets of size $k+1$ work. Finally $m\ge2k+1$ is necessary,
and at equality all $k$-subsets as blocks suffice.
\end{proof}

\subsection{Why the inverse theorem uses Lie algebras}
\begin{proposition}\label{prop:assoc}
For an associative pair, $\rho$ is $1$, $2$ or $\infty$.
In particular, realization at one arity $k\ge2$ implies
realization at every such arity.
\end{proposition}
\begin{proof}
Since $\alpha(Q)$ is closed under multiplication,
$A=K1+\alpha(Q)$ and $\alpha(Q)$ is an ideal in $A$. Its image
in $A/J$ is therefore the full product of the active simple
factors, with zero on inactive factors. Denote this product by
$P$ and the image of $L$ by $B\subseteq P$.

Suppose $\rho>2$. Each singleton is a face, so \eqref{eq:defect}
and \eqref{eq:weight} say that $B$ projects onto each factor
and each product of two distinct factors. Hence $B=P$. Indeed,
for a fixed $i$ choose for each $j\ne i$ an element of $B$
with identity at $i$ and zero at $j$. Their product isolates the
identity at $i$. Multiplying by elements projecting onto the
$i$th factor recovers that entire factor inside $B$. This uses
units only in the simple factors. For at most one active block
the conclusion is immediate. Thus $L+Z_Q(\Theta)=Q$ and
\eqref{eq:infty} gives $\rho=\infty$. Apply Theorem~\ref{th:arity}.
\end{proof}

All three cases occur. The pair $(K,0)$ with ordinary multiplication
has capacity one, while with zero multiplication it has infinite
capacity. For $Q=K\times K$ and $L$ the diagonal, there are two
active singleton facets and both are needed, so $\rho=2$.
In fact for a separable quadratic extension $E/K$, the associative
pair $(E,K)$ has capacity one over $K$ and becomes this diagonal
example over $E$. Thus the two finite values can occur along
one field tower.

\section{What changes under extension of scalars?}\label{sec:scalar}

For an arbitrary, possibly transcendental, extension $F/K$ we use
\emph{separable} in the sense that each finitely generated
subextension is separably generated. Equivalently $F\otimes_K\bar K$
is reduced \cite[Tags 030W and 030V]{Stacks}. This convention agrees with the usual one for algebraic
extensions.

Core-freeness persists over every field. Indeed start with $L_0=L$
and let $L_{a+1}$ consist of the $x\in L_a$ with
$[Q,x]\subseteq L_a$ in the Lie case, or $Qx+xQ\subseteq L_a$
in the associative case. The stable value is the largest ideal
inside $L$. Each step is an intersection of kernels of linear maps
defined using a basis of $Q$, hence commutes with field extension.

\subsection{The block map}
Let $Z_i$ be the center of $A_i$ in \eqref{eq:A}. It is a finite
field extension of $K$. Write
\[
 (Z_i\otimes_K F)_{\red}=\prod_{b\in P_i} Z'_{i,b}
\]
for the product of residue fields of the finite commutative
Artinian algebra.

\begin{proposition}\label{prop:base}
The operator algebra of the extended pair is $A_F=A\otimes_K F$,
and
\[
 A_F/\Jac(A_F)\simeq\prod_{i\in\Theta}\prod_{b\in P_i}
                   A_i\otimes_{Z_i}Z'_{i,b}.
\]
The map $p:\Theta_F\to\Theta$ forgetting the second index satisfies
\begin{align}
 \Delta_Q&=\{p(C):C\in\Delta_{Q_F}\},\label{eq:faces}\\
 r_F(U)&\le r_F(p^{-1}p(U))\le r_K(p(U))
                      \qquad(U\subseteq\Theta_F),\label{eq:ranks}
\end{align}
where $r_F$ abbreviates $r_{Q_F,L_F}$. If $F/K$ is separable,
or all $Z_i/K$ are separable, the second inequality is an equality.
\end{proposition}
\begin{proof}
The operator words span $A$ and extend linearly to $F$. The
representation remains faithful by exactness. The ideal $J\otimes F$
is nilpotent. In each factor of $(A/J)\otimes F$ the ideal
generated by the nilradical of $Z_i\otimes F$ is nilpotent.
Dividing these out gives the displayed product of central simple
algebras over their respective centers \cite[Tag 074H]{Stacks}.
The preimage of the removed ideal is nilpotent, since a power
lies in $J\otimes F$, and the remaining quotient is semisimple.
This identifies the radical. There is no enlargement beyond
$J\otimes F$ when the center tensors are reduced, in particular
under either separability hypothesis \cite[Tag 030U]{Stacks}.

Write $E'_b$ for the lifted ideal indexed by a block of $\Theta_F$,
using $b$ for the whole index. By the uniqueness argument of
Lemma~\ref{lem:stable},
\begin{equation}\label{eq:lift}
 E_i\otimes F=\sum_{p(b)=i}E'_b .
\end{equation}
For a nonzero fine product replace each factor by the larger
left side and discard repeated coarse indices. Faithfulness of
scalar extension gives a coarse face. Conversely, extend a
nonzero coarse product and expand using \eqref{eq:lift}. Some
nonzero term uses one fine block above each coarse block. This
proves \eqref{eq:faces}.

For $S\subseteq\Theta$ we have
$Z_Q(S)\otimes F\subseteq Z_{Q_F}(p^{-1}S)$, with equality
when the radical is preserved, by taking kernels of the maps to
the selected factors. Passing to the quotient by the sum with
$L_F$ proves the second comparison in \eqref{eq:ranks}. The first
is monotonicity in the set of blocks.
\end{proof}

Taking images of any witnessing faces proves
$w_j(Q,L)\le w_j(Q_F,L_F)$, including infinite weights.
Taking $U=\Theta_F$ in the equality case gives invariance of the
number of finite entries. For associative pairs this and
Proposition~\ref{prop:assoc} show that the entire set of
realizable arities is unchanged by separable extension. Indeed
the set is all $k\ge2$ precisely when the finite part is empty,
and is empty otherwise. More generally, if all center tensors remain fields,
the block map is bijective and all weights are unchanged.
The simple algebras themselves may have become matrix algebras.

\subsection{One finite group for all separable extensions}
Choose a finite Galois extension $M/K$ containing the normal
closures of the maximal separable subextensions of the $Z_i/K$.
Write $\Gamma=\Gal(M/K)$, $\Theta_*=\Theta_M$ and
$\Delta_*=\Delta_{Q_M}$. The semilinear action of $\Gamma$ permutes
the blocks and the faces. For a subgroup $H$ and a subset $U$ write
$HU=\bigcup_{h\in H}hU$. For any $F/K$ place $F,M$ in a common
overfield and let $H_F$ be the image of $\Gal(MF/F)$ in $\Gamma$.
This image has fixed field $M\cap F$ in $M$, so it agrees with
the subgroup in Theorem A. Different placements give conjugate
subgroups.

\begin{theorem}[Orbit formula]\label{th:orbit}
For every separable extension $F/K$,
\begin{equation}\label{eq:orb}
 w_j(Q_F,L_F)=\min\{a\ge1:r_M(H_F(C_1\cup\cdots\cup C_a))\ge j,\
                                      C_i\in\Delta_*\}.
\end{equation}
One may arrange $[M:K]\le d!$. If the operator quotient over $M$
is a product of matrix algebras over $M$, the formula holds for
every $F/K$.
\end{theorem}
\begin{proof}
First take $F=M^H$. Each factor over $F$ gives a single $H$-orbit
of factors over $M$. Indeed the radical is preserved over $M/F$.
A nonempty proper invariant subset over one factor would give a
nontrivial central idempotent of that factor by descent of the
sum of the corresponding central idempotents. The block map is
therefore the orbit map. By \eqref{eq:faces} every coarse face $D$
has a lift $C$ with $p(C)=D$ and $p^{-1}(D)=HC$. Apply \eqref{eq:ranks} to unions of
such faces. This argument applies to any finite Galois step.

Over $M$ the centers are purely inseparable extensions of $M$.
Indeed the separable parts split according to their embeddings
and the remaining purely inseparable parts are linearly disjoint
from a separable extension. If $F/K$ is separable, $MF/M$ is
separable, so those centers stay fields. Thus passage from $M$
to $MF$ preserves all blocks, faces and ranks. The action of
$\Gal(MF/F)$ on these blocks is the restriction action through
$H_F$. The finite Galois step $MF/F$ now gives \eqref{eq:orb}. If the centers over $M$
are all $M$ itself the same argument works for arbitrary $F$.

Finally take the compositum of precisely the normal closures
specified above. Its group acts faithfully on the set of embeddings
of the separable parts, with their original block labels, since
their images generate $M$. These embeddings index $\Theta_*$
and $|\Theta_*|\le d$ by Section~\ref{sec:ops}.
\end{proof}

\begin{corollary}\label{cor:dist}
For a finite separable extension $F/K$ and any finite entry,
\[
 w_j(Q,L)\le w_j(Q_F,L_F)
       \le [M\cap F:K]\,w_j(Q,L)\le[F:K]\,w_j(Q,L).
\]
\end{corollary}
\begin{proof}
For each face $C$ used at the base field, write $\Gamma C$
as a union of $H_FgC$, taking one $g$ for each right coset
$H_Fg$. Every $gC$ remains a face. The cost of covering the
same set is at most $[\Gamma:H_F]$ per original face. The
rank is unchanged in \eqref{eq:orb}.
\end{proof}

\begin{proof}[Necessity in Theorem A]
The extension in Theorem A may be any prescribed finite Galois
extension, whether or not it splits the separable parts of the
centers. Apply Corollary~\ref{cor:dist} with base field $M^H$
to $M^J/M^H$ for $J\le H$, using an auxiliary splitting field
as needed. This gives \eqref{eq:tower}. Ordering follows from
the definition and conjugacy invariance from scalar transport
along the $K$-isomorphisms of fixed fields. For any $g\in\Gamma$
use the tower bounds through $D=H\cap gJg^{-1}$ to obtain
\[
 a_j(J)=a_j(gJg^{-1})\le a_j(D)\le [H:D]a_j(H).
\]
Minimize over $g$. Conversely, apply the directed bound in both
directions for nested subgroups, using \eqref{eq:delta}.
\end{proof}

\section{From supports to solvable Lie algebras}\label{sec:real}

We first translate between two kinds of data. A family of subsets
specifies the cost of a support, and two linear codes specify
how much rank it carries. In the Lie algebra each allowed subset
will be represented by a chain of matrix units.

\subsection{Relative support dimensions}
Let $M/K$ be finite Galois with group $\Gamma$. Let $S$ be a
nonempty finite $\Gamma$-set. On $M^S$ let $g$ send $a e_s$ to
$g(a)e_{gs}$ for each coordinate vector $e_s$. Take invariant
linear subspaces $C_0\subsetneq C_1\subseteq M^S$ and write
$M^U$ for the vectors supported in $U\subseteq S$. Put
\begin{equation}\label{eq:support}
 R(U)=\dim_M(C_1\cap M^U)-\dim_M(C_0\cap M^U).
\end{equation}
Let $(F_x)_{x\in X}$ be a covering of $S$ by nonempty sets,
indexed by a finite $\Gamma$-set, with $F_{gx}=gF_x$.
Repetitions and containments are allowed. Define
\begin{equation}\label{eq:codes}
 h_j(H)=\min\{a\ge1:R(H(F_{x_1}\cup\cdots\cup F_{x_a}))\ge j,\
                            x_i\in X\}.
\end{equation}
For singleton sets and trivial $H$ this is the usual relative
generalized Hamming weight. For ordinary supports, Luo, Chen
and Han Vinck \cite{Luo} study which hierarchies admit nested
optimal subcodes. Here the covering varies with the realization,
and every subgroup acts on the same covering. A single set can
supply several dimensions, so consecutive finite weights may coincide.

\begin{theorem}\label{th:codes}
There is a pair $(Q,L)$ over $K$ with $Q$ a solvable Lie algebra,
nilpotent by abelian, such that
$w_j(Q_F,L_F)=h_j(H_F)$ for every extension $F/K$. When $X$ is
free as a $\Gamma$-set one can take
\begin{equation}\label{eq:dim}
 \dim_K Q=|S|-\dim_M C_0+\sum_{x\in X}\binom{|F_x|+1}{2}.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Ordering and descent.} If necessary replace $X$ by
$\Gamma\times X$, with left translation on the first factor only,
and assign $gF_x$ to $(g,x)$. The covering as a collection of
sets is unchanged. For a free action choose a total order on
$F_x$ at one label in each orbit and transport that order to all
labels in the orbit. Adjoin a new first index $*$ fixed by $\Gamma$.

Put $T^*=M^S/C_0$, let $T$ be its dual, and set
\[
 \chi_s=e_s+C_0,\quad \chi_*=0,\quad
 W=C_1/C_0\subseteq T^*,\qquad B=W^\perp\subseteq T.
\]
The image of $C_1\cap M^U$ in $T^*$ equals the intersection
of $W$ with the image of $M^U$, since $C_0\subseteq C_1$. Hence
\begin{equation}\label{eq:dualrank}
 R(U)=\dim_M\bigl(W\cap\spn_M\{\chi_s:s\in U\}\bigr).
\end{equation}

For each $x$ take the Lie algebra $N_x$ of strictly lower
triangular matrices on the ordered set $\{*\}\cup F_x$. Denote
the matrix units by $u^x_{b,a}$ for $b>a$. The abelian Lie algebra
$T$ acts by diagonal commutators. Define
\begin{equation}\label{eq:matrix}
 Q'=T\ltimes N,\quad N=\bigoplus_x N_x,\quad L'=B\subseteq T,
 \qquad [t,u^x_{b,a}]=(\chi_b-\chi_a)(t)u^x_{b,a}.
\end{equation}
If an ideal lies in $B$, bracketing its elements with all
$u^x_{b,*}$ shows that every $\chi_b$ vanishes on it. These
characters span $T^*$, so the ideal is zero. Also $B\ne T$.
The action on $T$ dual to the semilinear action on $T^*$,
together with $g(a u^x_{b,c})=g(a)u^{gx}_{gb,gc}$, preserves
the bracket and $L'$. By Galois descent \cite[Theorem 2.14]{Conrad}
the fixed spaces give a pair over $K$ extending to $(Q',L')$.
Core-freeness follows by extension. The invariant ideal $N$ is
nilpotent with abelian quotient, and counting units gives
\eqref{eq:dim}. No averaging is required.

\emph{The operator blocks.} Denote the operator algebra of $Q'$
by $A'$. Let $\Lambda$ be the distinct weights of $T$ on $Q'$,
including zero. The ideal generated by $\ad N$ is nilpotent.
Indeed give $T$ height zero and each unit height equal to the
distance between its indices. Operators from $T$ preserve height
and those from $N$ strictly increase it on every nonzero term.
The diagonal algebra generated by $1$ and $\ad T$ contains
the projections $e_\lambda$ onto the weight spaces. For each
$\mu\ne\lambda$ choose separately a $t_\mu$ with
$\lambda(t_\mu)\ne\mu(t_\mu)$ and take the product
\[
 e_\lambda=\prod_{\mu\ne\lambda}
 \frac{\ad t_\mu-\mu(t_\mu)1}{\lambda(t_\mu)-\mu(t_\mu)} .
\]
This works over finite fields too. The diagonal algebra meets
the strictly height-increasing ideal trivially. Thus the quotient
by the radical is $M^\Lambda$ and $E_\lambda=A'e_\lambda A'$
by idempotence and Lemma~\ref{lem:stable}. For $D\subseteq\Lambda$
the common kernel of the block maps is $N$ plus the annihilator
in $T$ of $\spn D$. Consequently
\begin{equation}\label{eq:weightspan}
 r_M(D)=\dim_M(W\cap\spn_M D).
\end{equation}

\emph{Comparing faces.} Every block face has its weights in
$\spn\{\chi_s:s\in F_x\}$ for some $x$. To see this, map $Q'$
to all quotients $T\ltimes N_x$, which jointly separate points.
Every operator induces an operator on each quotient. A nonzero
product witnessing a face remains nonzero on at least one of
them, so none of its projections $e_\lambda$ can vanish there.
All weights there are zero or differences of the indicated
characters.

Conversely list $F_x$ as $s_1<\cdots<s_m$. Start with
$u^x_{s_1,*}$, apply $e_{\chi_{s_1}}$, and for $i=2,\ldots,m$
apply $\ad u^x_{s_i,s_{i-1}}$ followed by $e_{\chi_{s_i}}$.
At step $i$ the result is $u^x_{s_i,*}$. The nonzero operator
product lies in the product of the corresponding lifted ideals.
Deleting repeated weights and zero leaves a face whose span
is precisely the span associated to $F_x$.

Both span comparisons persist under taking translates, unions
and $H$-saturations, since translating characters commutes with
the semilinear action. Thus \eqref{eq:dualrank} and
\eqref{eq:weightspan} give the same maximum rank at any cost.
The quotient over $M$ is split. Applying the proof of
Theorem~\ref{th:orbit} to $MF/F$ proves the assertion for all $F$.
\end{proof}

\subsection{Recovering a support description}
\begin{corollary}\label{cor:replace}
Every pair of either kind has the same weight sequence over
all separable extensions as a single solvable Lie pair over $K$.
\end{corollary}
\begin{proof}
Use the field $M$ of Theorem~\ref{th:orbit}. In $(Q_M)^*$ put
$V_b=\im(\alpha_{M,b}^*)$ for the dual of the map to block $b$,
and $W=L_M^\perp$. Taking annihilators in \eqref{eq:defect} gives
\[
 r_M(U)=\dim_M\Bigl(W\cap\sum_{b\in U}V_b\Bigr).
\]
If the full rank is zero take the abelian pair $(K,0)$.
Otherwise choose for each active block a basis of $V_b$.
Include also every translate of every chosen vector with its
translated block label, retaining separate indices for repetitions.
More explicitly the indices are triples $(g,b,v)$ for $g\in\Gamma$
and $v$ in the chosen basis at $b$, assigned to block $gb$.
Let $\Gamma$ act by left translation on $g$ and map the coordinate
vectors of $M^S$ on this index set to $gv$. This defines an
equivariant linear map $\Phi$ to $(Q_M)^*$. Use $C_0=\ker\Phi$,
$C_1=\Phi^{-1}(W)$. The full rank is positive, so
$C_1/C_0\simeq W\cap\im\Phi\ne0$. Replace each active facet by all indices
assigned to its blocks. For any union of these sets the relative
rank equals the original rank by the displayed formula, including
after saturation. Extending faces to active facets after dropping
inactive blocks cannot lower rank. The claim follows from
Theorems~\ref{th:orbit} and \ref{th:codes}.
\end{proof}

\section{Realizing the greatest admissible table}\label{sec:env}

We now construct a covering for the array in Theorem B.
The labels of the covering will be elements of regular orbits.
The coordinates of the code will be transversals of partitions.
The distinction between labels and coordinates is useful because
only the labels have unit cost in \eqref{eq:codes}.

\subsection{The partitions}
For each $H\le\Gamma$ and $1\le\ell\le r$ take $a_\ell(H)$
disjoint copies of the left regular $\Gamma$-set, tagged by
$(H,\ell)$. Their disjoint union $X$ is free, of size
\[
 N=|\Gamma|\sum_{H\le\Gamma}\sum_{\ell=1}^r a_\ell(H).
\]
Let $D_{H,\ell}$ consist of the points of $H$ in all copies
with that tag. The distinct translates $gD_{H,\ell}$ partition
the part of $X$ with that tag. For each $j$ collect the distinct
parts for $\ell\ge j$ into a family $\mathcal P_j$. Its members
are disjoint, and $\mathcal P_{j+1}\subseteq\mathcal P_j$.

Let $S_j$ be the set of transversals of $\mathcal P_j$, each
tagged by $j$. A transversal consists of exactly one point from
each part and no other points. In particular
\begin{equation}\label{eq:transsize}
 |S_j|=\prod_{H\le\Gamma}\prod_{\ell=j}^r
               \bigl(|H|a_\ell(H)\bigr)^{[\Gamma:H]}.
\end{equation}
Set $S=\coprod_j S_j$. The group acts on these sets by translating
the chosen points. Use the equivariant covering
\[
 F_x=\{(j,D)\in S:x\in D\}\qquad (x\in X).
\]
Every transversal contains a point. Every point belongs to a
transversal at level one, so all $F_x$ are nonempty.

\begin{lemma}\label{lem:trans}
Take $C_0=0$ and let $C_1$ be spanned by the $r$ characteristic
vectors of the separate $S_j$. For $Y\subseteq X$ put
$U(Y)=\bigcup_{x\in Y} F_x$. Then
\[
 R(U(Y))\ge j\quad\Longleftrightarrow\quad
             P\subseteq Y\text{ for some }P\in\mathcal P_j .
\]
\end{lemma}
\begin{proof}
All of $S_j$ is covered if and only if every transversal of
$\mathcal P_j$ meets $Y$. If no part is contained in $Y$, choose
one point outside $Y$ from each part to get a missed transversal.
Conversely a part inside $Y$ forces a meeting. By nesting, the
fully covered levels form an initial segment. Because the words
of the chosen basis have disjoint supports, the dimension of
the subcode supported in $U(Y)$ is the length of this segment.
\end{proof}

\subsection{Counting the orbits}
\begin{proof}[Proof of Theorem B and the numerical assertion of Theorem A]
For $J\le\Gamma$ we have $J U(Y)=U(JY)$. By
Lemma~\ref{lem:trans} the cost at level $j$ is the smallest
number of $J$-orbits needed to cover a single part $gD_{H,\ell}$
with $\ell\ge j$. All orbits meeting that part are necessary,
and one label from each is sufficient.

In one regular copy the points $gh_1,gh_2$ with $h_1,h_2\in H$
lie in the same $J$-orbit if and only if
$h_2h_1^{-1}\in H\cap g^{-1}Jg$. The number of orbits meeting
the entire part is therefore
\[
 a_\ell(H)[H:H\cap g^{-1}Jg].
\]
Minimizing over $g$ gives $\delta(H,J)a_\ell(H)$, since inversion
permutes $\Gamma$. Minimizing over the tags yields exactly
$b_j(J)$ in \eqref{eq:env}. Theorem~\ref{th:codes} realizes all
these numbers by one pair, and $C_1$ has dimension $r$, so no
later weight is finite. This also proves the asserted rule for
arbitrary $F/K$ for this pair.

Taking $H=J$, $\ell=j$ gives $b_j(J)\le a_j(J)$. If a table
$c\le a$ satisfies \eqref{eq:row}--\eqref{eq:tower}, then
\[
 c_j(J)\le\delta(H,J)c_j(H)\le\delta(H,J)a_\ell(H)
                 \qquad(\ell\ge j).
\]
Thus $c\le b$. Necessity in Theorem A applies to every realizable
table, including $b$, so $b$ is the greatest realizable minorant.
If $a$ itself satisfies the conditions take $c=a$ to obtain
$b=a$, proving sufficiency.
\end{proof}

\subsection{Linear dimension for a fixed group and row length}

Formula~\eqref{eq:transsize} can make the preceding construction
large. Its advantage is that the lower code is zero.
Allowing a nonzero lower code avoids listing transversals. The
condition on one level is an OR of ANDs on disjoint sets of
labels. In the language of monotone span programs \cite{KW},
the selected coordinates must span a fixed target modulo a
subspace. We implement this test on each level in a way that
commutes with the group action.

\begin{proposition}\label{prop:size}
With $N=|X|$ as above, the array $b$ of Theorem B has a Lie
realization satisfying the all-fields assertion of Theorem A and
\begin{equation}\label{eq:linear}
 \dim_K Q\le \tfrac12 Nr(r+3).
\end{equation}
It has a nilpotent ideal of class at most $r$ with abelian
quotient. In particular, let $d_{\min}(a)$ be the least dimension
of $Q$ realizing an admissible table $a$, taking the minimum
over the union of the two algebra classes. With
$A_{\max}=a_r(\{1\})$ and $s(\Gamma)$ the number of subgroups,
\[
 A_{\max}\le d_{\min}(a)\le
 \tfrac12 |\Gamma|s(\Gamma)r^2(r+3) A_{\max}.
\]
\end{proposition}
\begin{proof}
Keep the free labels $X$ and the families $\mathcal P_j$.
Write $\ell(x)$ for the second component of the tag of $x$.
Use the new coordinates and covering
\[
 S'=\{(j,x):x\in X,\ 1\le j\le\ell(x)\},\qquad
 F'_x=\{(j,x):1\le j\le\ell(x)\}.
\]
At level $j$ let $v_{j,P}$ be the indicator of $\{j\}\times P$
for $P\in\mathcal P_j$. Define
\[
 C_{1,j}=\spn_M\{v_{j,P}:P\in\mathcal P_j\},\qquad
 C_{0,j}=\Bigl\{\sum_{P\in\mathcal P_j} c_Pv_{j,P}:
                           \sum_{P\in\mathcal P_j}c_P=0\Bigr\}.
\]
The indicators at each level have disjoint supports. The equation
on their coefficients has rank one in every characteristic and
is preserved by semilinear transport. Take direct sums over the
levels to get $C'_0\subset C'_1$ of relative dimension $r$.

For $Y\subseteq X$ let $q_j$ count the parts of $\mathcal P_j$
contained in $Y$. On the support $\bigcup_{x\in Y} F'_x$ the two
shortened codes from $C_{1,j}$ and $C_{0,j}$ have dimensions $q_j$ and
$\max(q_j-1,0)$, respectively. Their difference is exactly
$\mathbf 1_{\{q_j>0\}}$. Thus Lemma~\ref{lem:trans} holds for
the new codes as well, for every $Y$, in particular for each
$JY$. The orbit count and Theorem~\ref{th:codes} give the same
table over all extensions.

Now $|S'|\le Nr$ and $|F'_x|\le r$, proving \eqref{eq:linear}
by \eqref{eq:dim}. Each triangular summand has size at most
$r+1$, so every bracket of length $r+1$ in their direct sum
vanishes by the height filtration. This identity descends to
$K$, giving the class bound and completing Theorem A.
For admissible $a$ the largest entry is $A_{\max}$ by
\eqref{eq:row} and \eqref{eq:tower}. Hence
$N\le|\Gamma|s(\Gamma)r A_{\max}$. Conversely, apply the
weight bound in Section~\ref{sec:ops} over $M$ to any realization.
\end{proof}

\begin{example}
Use the attainable rows $(2,2)$ and $(4,4)$ of the quadratic
example following Theorem B. Each tag level has twelve labels.
At levels one and two there are respectively six and three parts
of size four. Thus the transversal construction has $4^6+4^3=4160$
coordinates. The new codes have $36$ coordinates and
$\dim C'_0=5+2=7$. The resulting Lie algebra has dimension
$36-7+12(1+3)=77$. This is an upper bound on $d_{\min}$.
\end{example}

\section{Sharp bounds and prescribed fields}\label{sec:fields}

\begin{proposition}\label{prop:sharp}
For every finite separable $E/K$ and $r\ge1$ a metabelian Lie
pair over $K$ attains the degree bound simultaneously at all
$r$ finite weights. One can also prescribe the initial capacity
as any positive integer and attain the bound there.
\end{proposition}
\begin{proof}
Take a normal closure $M/K$ with group $\Gamma$.
Use $r$ disjoint regular $\Gamma$-sets, a covering by singletons,
$C_0=0$, and $C_1$ spanned by the characteristic vectors of the
$r$ sets. A full regular set costs exactly $[\Gamma:H]$
singletons after $H$-saturation. Each additional unit of rank
requires a further full set. Thus Theorem~\ref{th:codes} gives
\[
 w_j(Q_{M^H},L_{M^H})=j[\Gamma:H]\qquad(1\le j\le r).
\]
Take $H=\Gamma$ and $H=\Gal(M/E)$. For the second assertion
use just the line of constant words on the entire union. Then
$\rho=r[\Gamma:H]$ at $M^H$. The triangular summands for
singletons are abelian, so both Lie algebras are metabelian.
\end{proof}

\begin{corollary}\label{cor:locus}
Fix $k\ge2$ and a finite Galois extension $M/K$ with group
$\Gamma$. The possible sets of $H\le\Gamma$ for which the
extended pair at $M^H$ is realizable at $k$ are precisely the
conjugacy-invariant families closed under passing to subgroups.
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{th:arity}, monotonicity under
extension and conjugacy invariance. Given such a family, take
one finite entry, equal to $k+1$ inside and $k$ outside. For
$J\le H$ there can only be an increase, and a strict increase
requires $[H:J]\ge2$. Since $k+1\le2k$, Theorem A applies.
Theorem~\ref{th:arity} gives the prescribed family. With $r=1$
the nilpotent ideal in Theorem A is abelian, so one can always
take a metabelian Lie algebra.
\end{proof}

In the biquadratic question of Section~\ref{sec:intro} take
the family consisting of $\Gal(M/E)$ and the trivial subgroup.
The capacities at the five fields are then
\[
\begin{array}{c|ccccc}
  \text{field} & K & E & E' & E'' & M\\ \hline
  \rho & k & k+1 & k & k & k+1
\end{array}
\]
where $E',E''$ are the other two quadratic subfields.

\begin{corollary}\label{cor:embed}
Given a nonempty finite list of finite separable extensions
$E_i/K$ and $k\ge2$, there exists a metabelian Lie pair over $K$
such that for every extension $F/K$ the pair is realizable at
$k$ over $F$ if and only if some $E_i$ admits a $K$-embedding
into $F$. The least possible finite degree
of such an $F$ is $\min_i[E_i:K]$.
\end{corollary}
\begin{proof}
Embed the $E_i$ into a common finite Galois extension $M/K$.
Take the family of subgroups contained in conjugates of the
$\Gal(M/E_i)$. For the pair from Corollary~\ref{cor:locus},
Theorem A identifies success over arbitrary $F$ with membership
of $H_F$ in this family. This says that $M\cap F$ contains some
$gE_i$. Indeed every $K$-embedding of $E_i$ into a common
algebraic closure of the compositum has image of this form by
normality and extension of embeddings. The degree claim follows
by taking a smallest $E_i$ and by the tower law.
\end{proof}

\section{Detecting inseparability by the first weight}\label{sec:limits}

For a pair over $K$ let $f_K=r_{Q,L}(\Theta)$ be the number
of finite weights and use $f_F$ after extending to $F$.
The next result concerns a \emph{fixed} extension. We allow
nonalgebraic extensions throughout.

\begin{theorem}\label{th:detect}
For an extension $F/K$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $F/K$ is separable.
 \item $f_F=f_K$ for every pair.
 \item Every metabelian Lie pair with $\rho_K<\infty$ has
 $\rho_F<\infty$.
\end{enumerate}
If $F/K$ is nonseparable, for every positive integer $a$ and
every $b\in\{a,a+1,\ldots\}\cup\{\infty\}$ there is a metabelian
Lie pair with $(\rho_K,\rho_F)=(a,b)$ and $f_K=1$.
Thus $f_F=1$ when $b$ is finite and $f_F=0$ otherwise.
\end{theorem}

\subsection{A finite witness to nonseparability}
Suppose $F/K$ is nonseparable. Then $K$ has characteristic
$p>0$. By the field criterion \cite[Tag 030W]{Stacks},
$F\otimes_K K^{1/p}$ contains a nonzero nilpotent. Only finitely
many elements of $K^{1/p}$ occur in a tensor expression for it.
Adjoin them to $K$ to obtain a finite purely inseparable extension
$E/K$. The inclusion $E\hookrightarrow K^{1/p}$ remains injective
after tensoring with $F$, so the same nonzero nilpotent occurs in
\[
 R=F\otimes_K E,\qquad 0\ne\eta\in\mathfrak n=\sqrt{(0)}\subset R,
 \qquad D=R/\mathfrak n .
\]
Indeed the inclusion also reflects vanishing of powers.
Each element of $R$ has $p$th power in $F$, hence is either a
unit or nilpotent. Thus $R$ is local and $D$ is a field.
\par
Choose $\ell\in E^*$ such that $\ell_F(\eta)\ne0$. Such a functional exists because the coordinate functionals for
any $K$-basis of $E$ separate points of $R$ after extension. In particular
\begin{equation}\label{eq:detect}
 \ell_F\notin\mathfrak n^\perp
    =\im\bigl(D^*\longrightarrow R^*\bigr),
\end{equation}
where the duals in \eqref{eq:detect} are over $F$. The
right-hand side may have dimension greater than one.

\subsection{One field block and several scalar blocks}
Use abelian $T=E\oplus K^m$ and abelian $V=E\oplus K^s$.
Let $T$ act on the first summand of $V$ by multiplication via
the projection $\pi:T\to E$, and on the $s$ lines by distinct
nonzero functionals $\lambda_i:T\to K$. Assume the combined
action is faithful. Put
\[
 Q=T\ltimes V,\qquad L=\ker\phi\subseteq T\quad(0\ne\phi\in T^*).
\]
Then $Q$ is metabelian and $L$ is core-free, since any ideal
inside $T$ acts trivially on $V$.

\begin{lemma}\label{lem:oneblock}
The first weight is the minimum number of subspaces needed
for their sum to contain the indicated functional. Use the
following list in each field.
\[
\begin{array}{c|c|l}
 \text{field} & \text{functional} & \text{subspaces}\\ \hline
 K & \phi & \pi^*E^*,\ K\lambda_1,\ldots,K\lambda_s\\
 F & \phi_F & \pi_F^*(\mathfrak n^\perp),\
                 F\lambda_{1,F},\ldots,F\lambda_{s,F}.
\end{array}
\]
If the sum of the entire list misses the functional the first
weight is infinite. There is at most one finite entry.
\end{lemma}
\begin{proof}
The adjoints from $V$ map $T$ into $V$ and kill $V$, generating
a square-zero ideal. The diagonal operators generated by $1$
and $\ad T$ form the product $K\times E\times K^s$. Indeed,
evaluate a polynomial ring on a basis of $T$ at the zero tuple,
the tuple of its projections to $E$, and the tuples of its
$\lambda_i$-values. Each evaluation generates its target field.
The scalar tuples are distinct and $[E:K]>1$, so the maximal
ideals are distinct. Apply the Chinese remainder theorem.

After extension the middle factor becomes $R$, with one residue
block $D$. The summand projections survive, and each active
lifted ideal is generated by the associated projection by
Lemma~\ref{lem:stable}. Its operators map into that summand
of $V$ and kill all other summands of $V$. Thus a face contains
at most one active block over either field. The block maps kill
$V$ and on $T$ are the scalar forms and the projection to $E$,
or after extension the composite $T_F\to R\to D$.
Taking annihilators in \eqref{eq:defect} gives the two lists.
The rank is one exactly when the sum of the chosen dual images
contains the line annihilating $L$ in $T^*$.
\end{proof}

\subsection{Prescribing the jump}
\begin{proof}[Proof of Theorem~\ref{th:detect}]
Proposition~\ref{prop:base} gives (i) implies (ii), and (ii)
implies (iii). For a nonseparable extension use the witness
above. Write $\ell$ also for $\ell\circ\pi$.

\emph{From one to infinity.} Take $T=V=E$ and $\phi=\ell$,
with no scalar summands. The sole active block contributes
all of $E^*$ over $K$ but misses $\ell_F$ over $F$ by
\eqref{eq:detect}. Lemma~\ref{lem:oneblock} proves the jump. Thus (iii) implies (i) by contraposition.

\emph{From one to a finite $n\ge2$.} Take $m=n-1$, $s=n$,
let $y_1,\ldots,y_{n-1}$ be the coordinate forms on $K^{n-1}$
and put
\begin{equation}\label{eq:lines}
 \phi=\ell,\qquad
 \lambda_i=y_i\ (i<n),\qquad
 \lambda_n=\ell-\sum_{i<n} y_i .
\end{equation}
The forms are distinct and nonzero in all characteristics.
Together with $\pi$ they give a faithful action. The $E$-block
alone suffices over $K$. Over $F$, write any expression
for the target as
\[
 \ell_F=v+\sum_{i<n} c_i y_{i,F}+
                  c_n\Bigl(\ell_F-\sum_{i<n}y_{i,F}\Bigr),
 \qquad v\in\pi_F^*(\mathfrak n^\perp).
\]
Evaluation on $(\eta,0)$ forces $c_n=1$. Comparison on the
other coordinates forces $c_i=1$ for every $i<n$. Hence all
$n$ scalar blocks are necessary and their sum suffices.
Both finite parts have length one.

\emph{Starting at $a$.} For $a<b<\infty$ start with
$n=b-a+1$, and for $b=\infty$ start with the first construction.
Adjoin $a-1$ independent scalar coordinates $z_i$ to $T$ and
one line of weight $z_i$ to $V$ for each. Extend the old maps
by zero on the new variables and use the single hyperplane
\[
 L=\ker\Bigl(\ell+\sum_{i=1}^{a-1}z_i\Bigr)\subseteq T.
\]
Each new line is necessary over both fields, and after removing
its contribution the old span problem remains. This adds $a-1$
to both costs with the usual convention for infinity. For
$b=a$ use Example~\ref{ex:affine} with $n=a$.
\end{proof}

\begin{example}\label{ex:tensor}
Let $K=\F_p(t)$ and $F=E=K(u)$ with $u^p=t$. The degree is $p$
by the $t$-adic valuation and
\[
 R=F[\varepsilon]/(\varepsilon^p),\qquad
 \varepsilon=1\otimes u-u\otimes1 .
\]
The functional extracting the coefficient of $u$ in the power
basis takes value one on $\varepsilon$ after extension. Thus even
this fixed degree-$p$ extension allows every jump in the theorem.
\end{example}

\begin{example}[A residue block of dimension two]\label{ex:mixed}
Let $s,X,Y$ be independent indeterminates over $\F_2$ and take
\[
 F=\F_2(s,X,Y),\quad t=Y^2+sX^2,\quad K=\F_2(s,t),
 \quad E=K(\alpha,\beta),\quad \alpha^2=s,\quad\beta^2=t .
\]
The elements $s,t$ are algebraically independent, since $Y$ is
transcendental over $\F_2(s,X)$. In particular,
$\operatorname{trdeg}_K F=1$. Thus $1,\alpha,\beta,\alpha\beta$
are a basis of $E/K$ by separation of the four exponent parities.
Also $s$ is not a square in $F$ by its valuation. In $R$, abbreviate
$1\otimes\alpha$ and $1\otimes\beta$ by $\alpha$ and $\beta$.
Then
\[
 \eta=\beta+Y+X\alpha,\qquad \eta^2=0,\qquad
 R\simeq F(\alpha)[\eta]/(\eta^2).
\]
Indeed the displayed presentation surjects onto $R$ and both
sides have dimension four over $F$. The coefficient of $\beta$
detects $\eta$. Reduction sends $\beta$ to $Y+X\alpha$ and
$\alpha\beta$ to $sX+Y\alpha$. The dual of the residue block is
therefore spanned by $(1,0,Y,sX)$ and $(0,1,X,Y)$, yet it
still costs only one block. This is why the proof uses the
whole space $\mathfrak n^\perp$ in \eqref{eq:detect}.
\end{example}

\begin{corollary}\label{cor:drop}
For every nonseparable $F/K$ and all integers $0\le v\le u$ with
$u\ge1$, there is a metabelian Lie pair with $f_K=u$, $f_F=v$.
\end{corollary}
\begin{proof}
Take the direct sum of $u-v$ copies of the jump from one to
infinity and $v$ split affine pairs with $n=1$ as in
Example~\ref{ex:affine}, using the direct sum of the subalgebras.
The resulting action is faithful and the subalgebra lies in the
abelian acting algebra, so the pair is core-free. The largest
nilpotent ideal of a direct sum is the sum of the largest
nilpotent ideals, by projection onto each summand and the
nilpotence of a finite direct sum. Thus the full defect ranks
add by Lemma~\ref{lem:stable} and \eqref{eq:defect}.
\end{proof}

\begin{proof}[Conclusion of Theorem C]
Combine Theorem~\ref{th:arity}, Proposition~\ref{prop:base},
Corollary~\ref{cor:dist}, Proposition~\ref{prop:sharp} and
Theorem~\ref{th:detect}.
\end{proof}

\Needspace{29\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{99}
\bibitem{Conrad}
K.~Conrad, \emph{Galois descent}, expository notes.
\href{https://kconrad.math.uconn.edu/blurbs/galoistheory/galoisdescent.pdf}{University of Connecticut}.

\bibitem{Gordon}
D.~M.~Gordon, \emph{La Jolla Covering Repository},
\href{https://ljcr.dmgordon.org/cover.html}{covering designs}.

\bibitem{KW}
M.~Karchmer and A.~Wigderson, On span programs, in
\emph{Proceedings of the Eighth Annual Structure in Complexity
Theory Conference}, IEEE, 1993, 102--111.
\href{https://www.math.ias.edu/~avi/PUBLICATIONS/MYPAPERS/KW93/proc.pdf}{Proceedings version}.

\bibitem{Li}
Y.~Li, Complete realization and minimal size of higher compatibility
obstructions, preprint (2026). \hexagon{2612.09272v1}.

\bibitem{LiGroup}
Y.~Li, Intrinsic structure and degree-spectrum classification of
compatibility obstructions, preprint (2026). \hexagon{2612.09279v1}.

\bibitem{Liu}
Z.~Liu, J.~Wang and X.-W.~Wu, On the relative generalized Hamming
weights of linear codes and their subcodes,
\emph{SIAM J. Discrete Math.} \textbf{24} (2010), 1234--1241.
\doi{10.1137/090770254}.

\bibitem{Luo}
Y.~Luo, W.~Chen and A.~J.~Han Vinck, The determination of the
chain good weight hierarchies with high dimension,
\emph{SIAM J. Discrete Math.} \textbf{17} (2003), 196--209.
\doi{10.1137/S0895480102416684}.

\bibitem{LMVC}
Y.~Luo, C.~Mitrpant, A.~J.~Han Vinck and K.~Chen,
Some new characters on the wire-tap channel of type II,
\emph{IEEE Trans. Inform. Theory} \textbf{51} (2005), 1222--1229.
\doi{10.1109/TIT.2004.842763}.

\bibitem{PMF}
J.~A.~Pinheiro, R.~A.~Machado and M.~Firer,
Combinatorial metrics: MacWilliams-type identities, isometries and
extension property, \emph{Des. Codes Cryptogr.} \textbf{87}
(2019), 327--340. \arxiv{1703.08271}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/074H}{Tag 074H},
\href{https://stacks.math.columbia.edu/tag/030U}{Tag 030U},
\href{https://stacks.math.columbia.edu/tag/030V}{Tag 030V} and
\href{https://stacks.math.columbia.edu/tag/030W}{Tag 030W}.

\bibitem{Wei}
V.~K.~Wei, Generalized Hamming weights for linear codes,
\emph{IEEE Trans. Inform. Theory} \textbf{37} (1991), 1412--1418.
\doi{10.1109/18.133259}.
\end{thebibliography}
\end{document}